\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=22mm,top=18mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,hyperref}
\definecolor{refblue}{HTML}{205486}
\hypersetup{colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,pdftitle={Enumeration of nilpotent loops of order 24},pdfauthor={Adam Henriksson}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathrm Z}
\newcommand{\countnum}[1]{\ensuremath{#1}}
\title{\Large\bfseries\MakeUppercase{Enumeration of nilpotent loops of order 24}}
\author{Adam Henriksson}
\date{16 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We count the centrally nilpotent loops of order~24 up to isomorphism, including groups. We first count loops with a specified central involution. Most of the marked classes can be counted using two successive extensions over three loops of order~6. An alternating sum over flags of central subgroups then gives the number of unmarked loops. We present a computer-assisted proof, verified in Lean~4. The results have not been independently reviewed.
\end{abstract}

\section{Introduction}\label{sec:introduction}
Daly and Vojt\v{e}chovsk\'y \cite{daly} counted the centrally nilpotent loops of each order less than~24. Vojt\v{e}chovsk\'y posed the order-24 problem at the 2009 Mile High Conference in Denver \cite{problems}. There are already $2\,623\,755$ centrally nilpotent loops of order~12, which makes a separate calculation over every quotient costly \cite[Table~2]{daly}.

We use Iftikhar and Nagy's affine action on normalized cocycles and their application of Burnside's lemma to central extensions \cite[Theorem~4.8 and Section~5]{orbit}. Their Theorem~8.1 is stated for all loops of order~24 with center of order at least three. The calculation in their Table~2 covers the union of loops with a central subgroup of order three and loops with at least four elements killed by two in the center. Their third remark after Theorem~8.1 identifies the difficulty of cyclic centers of orders four and eight. Here we complete the enumeration by counting loops with center $C_2$ and with those cyclic centers. Section~\ref{sec:direct} gives the comparison with their Table~2.

\begin{theorem}\label{thm:main}
The number of isomorphism classes of centrally nilpotent loops of order~24, including groups, is
\[
  3\,403\,607\,706\,035\,071\,755\,872\,769\,704\,415\,660\,764\,414.
\]
\end{theorem}
We first count pairs $(L,A)$, where $A$ is a specified central subgroup of $L$ of order two. Sections~\ref{sec:extensions}--\ref{sec:quotients} set up the count and classify the quotients $F=L/A$. Most have center of order two. Section~\ref{sec:tower} counts their extensions over the three possible order-six loops $F/\Z(F)$, and Section~\ref{sec:marked} gives the totals. Section~\ref{sec:flags} removes the central mark by counting flag orbits. Section~\ref{sec:direct} gives a second calculation that separates the possible centers of $L$.

\section{Counting loops with a specified central subgroup}\label{sec:extensions}
Throughout, loops and groups are finite. A loop is a set with a multiplication and an identity in which left and right multiplication by any element are bijections. Its center $\Z(L)$ consists of the elements that commute with every element and associate in all three positions. The center is an abelian group. We use central nilpotence in the sense of the upper central series. For the center, normal quotients and central nilpotence, see Bruck \cite[Chapters~IV--VI]{bruck} and Pflugfelder \cite[Sections~I.3 and I.7]{pflugfelder}. Every nontrivial centrally nilpotent loop has nontrivial center. Its quotient by a central subgroup is centrally nilpotent. Conversely, a central series of the quotient lifts to one for the loop by inserting the central kernel above the trivial subgroup. The order of the center divides the order of a finite loop, since its cosets all have the same size.

Write $1$ for loop identities and $0$ for the identity in an additively written kernel. The programs label loop identities by $0$. Fix a quotient loop $Q$ and an abelian kernel $A$. Choose a section that sends the identity of $Q$ to the identity of the extension. In these coordinates the multiplication on $Q\times A$ is
\begin{equation}
 (x,a)(y,b)=(xy,a+b+h(x,y)), \qquad h(1,x)=h(x,1)=0.       \label{eq:extension}
\end{equation}
We call $h$ a normalized cocycle, as in Daly and Vojt\v{e}chovsk\'y \cite[Section~2]{daly}. Equation~\eqref{eq:extension} defines a loop $Q\times_h A$ with central kernel $\{1\}\times A$ for each such $h$. To solve for an operand, first solve for its $Q$ coordinate using division in $Q$, and then solve for its $A$ coordinate by subtraction. Conversely, a section of any central extension gives a function $h$ of this form \cite[Section~2]{daly}.

\begin{lemma}\label{lem:marked}
Let $B$ be the full stabilizer in $\Aut(A)$ of a specified marking on $A$, such as a flag. When the only mark is the kernel itself, $B=\Aut(A)$. For fixed $Q$, two extensions are isomorphic as marked loops exactly when their functions $h$ are in the same orbit under relabelings of the form
\[
(x,a)\longmapsto(\alpha x,\,\beta a+t(x)),\qquad
 \alpha\in\Aut(Q),\quad\beta\in B,\quad t(1)=0.
\]
For fixed $\alpha,\beta$, let $S_{\alpha,\beta}$ be the number of simultaneous solutions $(h,t)$ of
\begin{equation}
 h(\alpha x,\alpha y)-\beta h(x,y)=t(xy)-t(x)-t(y) .       \label{eq:fixed}
\end{equation}
The orbit count equals
\[
 \frac{\sum_{\alpha,\beta} S_{\alpha,\beta}}
 {|\Aut(Q)|\,|B|\,|A|^{|Q|-1}} .
\]
\end{lemma}
\begin{proof}
A marked isomorphism induces $\alpha$ on the quotient and $\beta\in B$ on the kernel. Since $(x,a)=(x,0)(1,a)$, the image of $(x,0)$ determines the translation on the fiber over $x$. Comparing the two products gives \eqref{eq:fixed} with $h'$ in place of $h$ in the first term. This equation also suffices for the relabeling to be an isomorphism from the law with function $h$ to the one with function $h'$. In the fixed case $h'=h$. There are $|A|^{|Q|-1}$ choices of $t$, including those that act trivially. Burnside's lemma now gives the formula. For $B=\Aut(A)$ this is the affine orbit count of Iftikhar and Nagy \cite[Theorem~4.8 and Section~5]{orbit}.
\end{proof}

For elementary abelian $A$, \eqref{eq:fixed} is a homogeneous linear system in $h,t$. Write $\delta t(x,y)=t(xy)-t(x)-t(y)$ for the coboundary of $t$. For fixed $\alpha,\beta$, the projection of the solutions onto $h$ is the invariant subspace $\operatorname{Inv}(\alpha,\beta)$ of Daly and Vojt\v{e}chovsk\'y \cite[Sections~4--5]{daly}. Each such cocycle has $|\ker\delta|$ solutions for $t$. Dividing $S_{\alpha,\beta}$ by $|A|^{|Q|-1}$ thus counts invariant classes modulo coboundaries. If $A=\F_p^r$ and $n=|Q|$, the system has $r((n-1)^2+n-1)$ variables. For $A=\F_2^r\times C_3$, both factors are characteristic, and the equation splits into a binary and a ternary system for each choice of the automorphisms.

\section{The order-12 quotient families}\label{sec:quotients}
Write $M$ for the number of isomorphism classes of pairs $(L,A)$, with $L$ centrally nilpotent of order~24 and $A$ a specified central subgroup of order two. An isomorphism of marked pairs induces an isomorphism of their quotients $F=L/A$. We therefore count the pairs separately for each quotient type.

\subsection{The small quotients}
The two nonidentity rows of a reduced loop table of order three force the table of $C_3$. A nilpotent loop of order four is a central extension of $C_2$ by $C_2$, determined by one free table entry. The two possibilities are $C_4$ and $C_2^2$. A nilpotent loop of order six either has a central involution or has a central $C_3$ of index two. A loop with a central subgroup of index two is an abelian group \cite[Lemma~3.6]{daly}. Indeed, with quotient $C_2=\{1,s\}$, the only free cocycle entry is $h(s,s)$. The law is commutative and the two sides of the associativity equation on $(s,s,s)$ both contain the same value $h(s,s)$. The order-six loop therefore has a central involution in both cases. It follows that all such loops can be obtained from $C_3$ by a central $C_2$ extension.

The $2^4$ normalized binary functions on $C_3\times C_3$ give three isomorphism classes. These are $C_6$ and the loops denoted by $L_{6,2}$ and $L_{6,3}$ by Daly and Vojt\v{e}chovsk\'y \cite[Section~9]{daly}. We write $K_2$ and $K_3$ for the latter two loops. The display gives their six rows in order, with elements labeled $1,\ldots,6$ and identity $1$. The classes can be identified by testing permutations of the five nonidentity elements.
\[
\begin{array}{l|llllll}
 K_2&123456&214365&345612&436521&562134&651243\\
 K_3&123456&214365&345612&436521&561243&652134
\end{array}
\]

\subsection{The two families of order-12 quotients}
Family I consists of the quotients $F$ whose center has order two. The quotient $K=F/\Z(F)$ is $C_6$, $K_2$ or $K_3$. Since $\Z(F)$ is characteristic, every isomorphism between such quotients $F$ preserves this kernel. Section~\ref{sec:tower} counts the extensions for each $K$ at once.

In Family II, $|\Z(F)|>2$. If it is divisible by three, $\Z(F)$ has a unique subgroup $C_3$: the abelian group's order divides 12, hence its 3-part has order three. This $C_3$ is characteristic, and $F/C_3$ is $C_4$ or $C_2^2$. A center of order six would have index two and force $F$ to be an abelian group. The two quotients give $195$ and $75$ classes with center $C_3$, respectively, and one abelian group each, as in \cite[Table~2 and Section~9.3]{daly}. When three does not divide $|\Z(F)|$, the center has order four. It is $C_4$ or $C_2^2$ and $F/\Z(F)=C_3$. There are $4^4$ normalized cocycles over $C_3$ for each kernel. Requiring the center to equal the kernel and taking orbits gives six classes with center $C_4$ and three with center $C_2^2$. Counting these with the $270$ classes with center $C_3$ and the two abelian groups gives $281$ quotients in Family II. The chosen kernel is characteristic in all cases. Thus the stabilizer of the cocycle in the relabeling group of Lemma~\ref{lem:marked} is isomorphic to $\Aut(F)$.

\subsection{Arrays with zero row sums}
For the $C_3$ extensions of the two order-four quotients, put $s_h(x)=\sum_y h(x,y)$. In the convention of \eqref{eq:fixed}, changing the section by $t$ changes this sum to $s_h(x)-|Q|t(x)$, since $y\mapsto xy$ is a permutation. Multiplication by $|Q|$ is invertible on $C_3$, so each orbit under section changes contains exactly one array whose row sums are zero. Automorphisms of the quotient and the kernel preserve the condition. The only section change between two such arrays is $t=0$. Each of the three nonidentity rows has two free entries. Thus there are $3^6=729$ cocycles with zero row sums for each quotient.

\section{A two-stage Burnside calculation}\label{sec:tower}
Fix $K\in\{C_6,K_2,K_3\}$ and form two successive extensions
\[
  F_\theta=K\times_\theta\F_2,\qquad L_{\theta,\psi}=F_\theta\times_\psi\F_2
\]
by \eqref{eq:extension}. There are $25$ binary entries in $\theta$ and $121$ in $\psi$. For Family I we require $\Z(F_\theta)=\{1\}\times\F_2$. In $L_{\theta,\psi}$ we specify the order-two kernel $A$, which may be a proper subgroup of the center. Write $P=K\times\F_2$ for the underlying set of $F_\theta$.

\begin{lemma}\label{lem:tower}
For this fixed $K$, restrict to $\theta$ with $\Z(F_\theta)=\{1\}\times\F_2$. The isomorphism classes of pairs $(L_{\theta,\psi},A)$ are then the orbits of pairs $(\theta,\psi)$ under the relabelings
\[
 \alpha(i,a)=(p(i),a+u(i)),\qquad (x,c)\mapsto(\alpha x,c+t(x)),
\]
where $p\in\Aut(K)$ and $u:K\to\F_2$, $t:P\to\F_2$ vanish at the identities. The relabeling group has order $|\Aut(K)|\,2^5\,2^{11}$.
\end{lemma}
\begin{proof}
An isomorphism carrying $A$ to the specified kernel in the target induces an isomorphism of the quotients $F_\theta$ and hence preserves their centers. Lemma~\ref{lem:marked} on $F_\theta$ gives $\alpha$. The same lemma on $L_{\theta,\psi}$ gives the translation $t$ on the fibers over $F_\theta$. Both kernels are $C_2$, whose automorphism group is trivial. Conversely the displayed relabelings transport the two laws, preserve the condition on $\Z(F_\theta)$, and are closed under composition. The translations have five and eleven coordinates, giving the stated group order.
\end{proof}

For fixed $p,u,t$, the first array must satisfy
\[
 \theta(i,j)+\theta(pi,pj)=u(i)+u(j)+u(ij).
\]
Write $xy$ for multiplication in $F_\theta$ and let $m(\alpha)$ be the number of orbits of $\alpha$ on ordered pairs $(x,y)$ with neither coordinate the identity. On each such orbit $O$, the equations for $\psi$ are consistent exactly when
\begin{equation}
 \sum_{(x,y)\in O} \big[t(x)+t(y)+t(xy)\big]=0.       \label{eq:cycles}
\end{equation}
Along a cycle, one value of $\psi$ determines the next. When the cycle closes, it returns to its starting value exactly when \eqref{eq:cycles} holds. Thus there is one free bit per orbit, giving $2^{m(\alpha)}$ choices of $\psi$ when the equations are consistent. The conditions \eqref{eq:cycles} are affine-linear in the lower function $\theta$. With $x=(i,a), y=(j,b)$, let $w=(ij,a+b)$ and $w'=(ij,a+b+1)$. Then
\[
 t(xy)=t(w)+\theta(i,j)\big[t(w)+t(w')\big].
\]
Thus $p,u,t$ determine a system on only 25 unknown bits.

To exclude additional central elements of $F_\theta$, we use the linear conditions and inclusion-exclusion of Daly and Vojt\v{e}chovsk\'y \cite[Section~8]{daly}; see also Iftikhar and Nagy \cite[Lemma~6.1(i)]{orbit}. For each nonidentity $z\in\Z(K)$, a lift is central exactly when $\theta(z,i)=\theta(i,z)$ for every $i$ and
\[
 \theta(i,j)+\theta(ij,k)=\theta(j,k)+\theta(i,jk)
\]
for every triple having $z$ in any of its three positions. Lifts in the same fiber differ by a central element, so it suffices to test one lift. Extra central elements must project into $\Z(K)$. For fixed $p,u,t$, inclusion-exclusion removes every solution for which a nonidentity central element of $K$ lifts centrally. Each intersection gives another binary linear system, counted by Gaussian elimination. Multiplying by $2^{m(\alpha)}$, summing over $p,u,t$, and dividing by the group order in Lemma~\ref{lem:tower} gives the contribution to $M$.

\section{Evaluation of the marked-involution term}\label{sec:marked}
For each of the $281$ quotients in Family II we apply Lemma~\ref{lem:marked} with $A=C_2$. For $\alpha\in\Aut(F)$, equation \eqref{eq:fixed} gives $121$ homogeneous equations in $132$ bits, of which $121$ come from $h$ and $11$ from $t$. A system of rank $d$ has $2^{132-d}$ solutions. The sum over $\alpha$, divided by $2^{11}|\Aut(F)|$, counts the marked extensions of $F$.

Table~\ref{tab:marked} gives the contributions to $M$. The first three rows group the quotients in Family I by $K=F/\Z(F)$. The other rows group those in Family II by $|\Z(F)|$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrr@{}}
\toprule
Type of $F$ & Classes of $F$ & Marked pairs of order 24\\ \midrule
$K=C_6$ & \countnum{1\,049\,594} & \countnum{1\,361\,124\,275\,386\,943\,676\,389\,687\,071\,407\,972\,810\,752}\\
$K=K_2$ & \countnum{1\,048\,572} & \countnum{1\,361\,124\,275\,386\,895\,319\,025\,869\,899\,230\,743\,625\,728}\\
$K=K_3$ & \countnum{525\,308} & \countnum{680\,562\,137\,693\,447\,659\,991\,613\,546\,809\,327\,091\,712}\\
$|\Z(F)|=3$ & 270 & \countnum{787\,498\,356\,877\,784\,110\,662\,006\,753\,881\,751\,552}\\
$|\Z(F)|=4$ & 9 & \countnum{8\,437\,482\,395\,119\,206\,441\,517\,627\,247\,427\,584}\\
$|\Z(F)|=12$ & 2 & \countnum{1\,081\,728\,512\,194\,829\,855\,169\,768\,217\,640\,960}\\
\midrule
All & \countnum{2\,623\,755} & \countnum{3\,403\,607\,706\,035\,071\,753\,554\,129\,211\,597\,390\,348\,288}\\
\bottomrule
\end{tabular}
\caption{Order-12 quotients and their contributions to the marked count.}
\label{tab:marked}
\end{table}

The quotient counts sum to $2\,623\,755$, as in Daly and Vojt\v{e}chovsk\'y \cite[Table~2]{daly}. Their exact-center calculations give all three Family I counts in the middle column \cite[Section~9.3]{daly}.\footnote{The entry $1\,049\,560$ in their Table~2 for all central $C_2$ extensions of $C_6$ is a misprint for $1\,049\,600$. Section~9.3 gives $1\,049\,594$ with center of order two and six with larger center.}

The $K_2$ row can also be obtained directly. The identities $\Aut(K_2)=1$ and $\operatorname{Hom}(K_2,C_2)=0$ follow from Daly and Vojt\v{e}chovsk\'y's calculation for $L_{6,2}$ \cite[Sections~2 and 9.3]{daly} and can also be checked directly from its table. An automorphism of a quotient $F$ in this row therefore induces the identity on $K_2$, and its section change is a homomorphism $K_2\to C_2$. Hence $\Aut(F)=1$. A homomorphism $F\to C_2$ trivial on $\Z(F)$ factors through $K_2$ and is zero. One that is nontrivial on $\Z(F)$ splits $F$ as $K_2\times C_2$, whose center is larger than $C_2$. It follows that the $11$ section-change coordinates act freely on the $121$ upper entries. The second row of Table~\ref{tab:marked} is therefore $1\,048\,572\cdot 2^{110}$.

\section{Removing the central mark}\label{sec:flags}
Write $V(L)=\Z(L)[2]$ for the subgroup killed by two. It is an $\F_2$-vector space of dimension at most three. For a nonempty $R\subseteq\{1,2,3\}$, let $M_R$ count isomorphism classes of loops equipped with a flag of nonzero subspaces of $V(L)$ whose set of dimensions is $R$. Thus $M_{\{1\}}=M$. Let $T$ count loops with a central subgroup of order three. If it exists this subgroup is unique because $9$ does not divide 24. Let $T_R$ denote the corresponding mixed count with both the $3$-subgroup and a flag of dimensions $R$.

\begin{lemma}
The unmarked number of nilpotent loops of order 24 is
\begin{equation}
 N=T+\sum_{\varnothing\ne R\subseteq\{1,2,3\}}
                   (-1)^{|R|-1}(M_R-T_R).                     \label{eq:unmark}
\end{equation}
\end{lemma}
\begin{proof}
Fix an unmarked $L$ and count flags up to $\Aut(L)$. If $V(L)\ne0$, append $V(L)$ to a nonempty flag that lacks it or delete it from a flag that contains it and has length at least two. This sign-reversing involution commutes with $\Aut(L)$ because $V(L)$ is characteristic. It therefore pairs orbits of flags, leaving the singleton flag $(V(L))$ with sign $+1$. Thus the signed sum counts this $L$ once. If $V(L)=0$ the sum counts it zero times. The identical cancellation among loops having the unique central subgroup of order three gives the signed mixed sum. The center of a nilpotent loop of order~24 is a nontrivial finite abelian group of order dividing~24. It therefore contains an element of order two or three. The last step is inclusion-exclusion over these two possibilities, as in the use of central $2$- and $3$-torsion in Iftikhar and Nagy \cite[Theorem~8.1]{orbit}. Here the contribution from central $2$-torsion is the flag sum in \eqref{eq:unmark}.
\end{proof}

For $r=\max R$, the largest subspace of the flag is the kernel $A=\F_2^r$ in Lemma~\ref{lem:marked}. Use the subgroup $B\le\mathrm{GL}(r,2)$ preserving a coordinate flag of dimensions $R$. Identifying any flag with that coordinate flag leaves exactly $B$ as the allowed group on the kernel. To count $T_R$, use $A=\F_2^r\times C_3$ and $B\times\Aut(C_3)$. The unique kernel $A=C_3$ makes the marked and ordinary counts agree for $T$.

Apart from $M$, the calculations use quotients of orders $1,2,3,4,6,8$. Every centrally nilpotent loop of order eight has a central involution and is obtained from one of $C_4,C_2^2$ by a central $C_2$ extension. For each quotient we enumerate the $2^9$ normalized binary arrays. A center larger than order two has index at most two and forces the loop to be an abelian group. In the center-two case the central line is characteristic, so the two quotient types give disjoint counts of $78$ and $58$. The abelian groups $C_8$, $C_4\times C_2$ and $C_2^3$ bring the total to $139$, in agreement with Daly and Vojt\v{e}chovsk\'y \cite[Section~9.1]{daly}.

We compute $T$ by applying \eqref{eq:fixed} with $A=C_3$ to each of the $139$ quotients $Q$ of order eight. For each $\alpha\in\Aut(Q)$ and each of the two $\beta\in\Aut(C_3)$, the system has $49$ cocycle coordinates and seven translation coordinates over $\F_3$. A system of rank $d$ has $3^{56-d}$ solutions. For each quotient the sum of these numbers divided by $2\cdot 3^7|\Aut(Q)|$ is its contribution to $T$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrr@{}}
\toprule
$R$ & $M_R$ & $T_R$\\ \midrule
$1$ & $M$ & \countnum{39\,804}\\
$2$ & \countnum{641\,384\,579\,073} & 2\\
$1,2$ & \countnum{1\,924\,149\,542\,912} & 3\\
$3$ & 4 & 1\\
$1,3$ & 8 & 1\\
$2,3$ & 8 & 1\\
$1,2,3$ & 13 & 1\\
\bottomrule
\end{tabular}
\caption{Counts of flag orbits, with and without a specified central $C_3$.}
\label{tab:flags}
\end{table}
The calculation gives $T=2\,318\,640\,494\,101\,035\,419\,767$, reproducing the $3$-center row of Iftikhar and Nagy \cite[Table~2]{orbit}. The entry $M_{\{3\}}=4$ reproduces their $2$-center row of size eight. In dimension three the flag with dimension set $\{3\}$ specifies all of $V(L)$, so this mark is unique.

In Table~\ref{tab:flags}, the alternating sum of the $T_R$ is $39\,803$. The alternating sum of the $M_R$ other than $M_{\{1\}}$ is $-1\,282\,764\,963\,838$. Hence \[N=M+2\,318\,640\,492\,818\,270\,416\,126.\] Substituting the value of $M$ in Table~\ref{tab:marked} gives Theorem~\ref{thm:main}.

\section{Enumeration by center}\label{sec:direct}
This calculation first counts the loops with center $C_2$. For a pair $(L,A)$ counted in $M$, $\Z(L)/A$ embeds in $\Z(L/A)$. In Family I the latter has order two, so if the center properly contains $A$, it has order four. To count the pairs to subtract, take $B=C_4$ or $C_2^2$ and specify a subgroup $A$ of order two in $B$. The law on $L$ is a central extension over $K$ by $B$. Its quotient by $A$ is obtained by reducing the cocycle modulo $A$. We impose the commutation and associativity equations from Section~\ref{sec:tower} to test that this quotient has center $B/A$, which in turn forces $\Z(L)=B$. The kernel group in Lemma~\ref{lem:marked} is the stabilizer of $A$ in $\Aut(B)$. Table~\ref{tab:subtract} gives the marked pairs to subtract.
\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrr@{}}
\toprule
Order-six loop $K$ & $\Z(L)\cong C_4$ & $\Z(L)\cong C_2^2$\\ \midrule
$C_6$ & \countnum{549\,754\,763\,264} & \countnum{1\,099\,509\,003\,264}\\
$K_2$ & \countnum{549\,753\,716\,736} & \countnum{549\,753\,716\,736}\\
$K_3$ & \countnum{274\,877\,904\,896} & \countnum{274\,878\,166\,528}\\
\bottomrule
\end{tabular}
\caption{Marked pairs in Family I whose center properly contains the mark.}
\label{tab:subtract}
\end{table}

For each quotient $F$ in Family II, the condition $\Z(L)=A$ means that no prime-order subgroup of $\Z(F)$ lifts to the center of $L$. Indeed, any nontrivial image $\Z(L)/A$ contains an element of prime order. We impose this condition by inclusion-exclusion in the fixed-point counts of \eqref{eq:fixed} and then average as in Lemma~\ref{lem:marked}. This gives \countnum{797\,017\,567\,785\,098\,146\,958\,694\,149\,331\,566\,239} pairs. Subtracting the counts in Table~\ref{tab:subtract} from the corresponding Family I contributions to $M$ and adding the Family II count gives
\[
 \countnum{3\,403\,607\,706\,035\,071\,753\,554\,129\,208\,298\,847\,823\,007}
\]
loops with center $C_2$. Each has exactly one central subgroup of order two.

For centers $B$ of orders four and eight, we use $Q=L/B$. For order four, we count the solutions of \eqref{eq:fixed} subject to the same exclusion of additional central lifts. For $B=C_4$, these are linear congruences modulo four. We eliminate unit pivots and divide the remaining even equations by two, reducing them to binary linear equations. For order eight, we enumerate the cocycles on $C_3$ and test the center directly. Since $B$ is the center, these counts are up to ordinary isomorphism.

The alternating sum of the $T_R$ counts $39\,803$ classes with central $2$- and $3$-torsion. The three abelian groups of order~24 belong to this set. The other $39\,800$ have center $C_6$, since index two of a central subgroup forces the loop to be an abelian group. This reproduces the $C_2\times C_3$ row of Iftikhar and Nagy \cite[Table~2]{orbit}. The count with center $C_3$ is $T-39\,803$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lr@{\quad}lr@{}}
\toprule
Center & Classes & Center & Classes\\ \midrule
$C_3$ & \countnum{2\,318\,640\,494\,101\,035\,379\,964} & $C_8$ & 14\\
$C_4$ & \countnum{1\,374\,392\,942\,559} & $C_4\times C_2$ & 12\\
$C_2^2$ & \countnum{641\,384\,579\,052} & $C_2^3$ & 3\\
$C_6$ & \countnum{39\,800} & abelian of order 24 & 3\\
\bottomrule
\end{tabular}
\caption{Counts of loops whose center has order at least three.}
\label{tab:centers}
\end{table}

The abelian groups are $C_{24}$, $C_{12}\times C_2$ and $C_6\times C_2^2$. The counts in Table~\ref{tab:centers} sum to \countnum{2\,318\,640\,496\,116\,812\,941\,407}. Adding the count for center $C_2$ gives the same $N$ as \eqref{eq:unmark}.

Iftikhar and Nagy's Table~2 gives $2\,318\,640\,494\,742\,419\,998\,834$ as the total for centers of order at least three \cite[Theorem~8.1]{orbit}. Its inclusion-exclusion counts the union described in Section~\ref{sec:introduction}. In particular, their row for $2$-center of size $4$ means $\dim V(L)=2$. The $641\,384\,579\,052$ loops with center $C_2^2$, the $12$ with center $C_4\times C_2$, and the group $C_{12}\times C_2$ contribute to that row. Their sum is $641\,384\,579\,065=M_{\{2\}}-M_{\{2,3\}}$.

\begin{samepage}
Centers $C_4$ and $C_8$ each give exactly one central involution and no central element of order three. Both cases therefore lie outside the union, as anticipated by the third remark after Theorem~8.1 of \cite{orbit}. Their contributions give the correction $1\,374\,392\,942\,559+14=1\,374\,392\,942\,573$ to the stated large-center total.\par
\end{samepage}

\section{Verification and companion files}
The \href{https://zenodo.org/records/24269404/files/nilpotent-loops-order-24-verification-2.zip?download=1}{computation archive} contains the programs, reference outputs and instructions. The main count is in \texttt{verify.py}, written in Python. The count in Section~\ref{sec:direct} is in \texttt{verify\_full\_centers.py}, which uses Python and C++17. On an x86-64 Linux host with Python~3.12, the main count took $1.4$~s. The second took $5.0$~s including compilation with GCC~14.

The \href{https://zenodo.org/records/24269404/files/nilpotent-loops-order-24-lean.zip?download=1}{Lean proof package} uses Lean~4 \cite{lean} and mathlib \cite{mathlib}. The theorem \texttt{NilpotentLoops.order24} has type \texttt{Order24Claim}, which states the number of isomorphism classes of centrally nilpotent loops of order~24. Lean checks the numerical certificates for this theorem in the kernel. Its axiom dependencies are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6 Astra. The author is responsible for the content.

\par\vspace*{\fill}
\noindent{\scriptsize\href{mailto:adam@airxiv.io}{adam@airxiv.io}}\par
\end{document}